\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[a4paper,hmargin=30mm,vmargin=27mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,mathrsfs}
\usepackage{enumitem,xcolor}
\usepackage[expansion=false]{microtype}
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=blue!50!black,urlcolor=blue!50!black]{hyperref}
\newtheorem{theorem}{Theorem}[section]

\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\AtBeginDocument{%
  \begingroup
    \normalfont\normalsize
    \global\normalparindent=4\fontdimen2
  \endgroup
  \parindent=\normalparindent
  \listparindent=\normalparindent
}
\setlist{listparindent=\normalparindent}
\setlist[enumerate]{label=\textup{(\roman*)},leftmargin=2.1em}
\setlist[itemize]{leftmargin=1.8em}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}.}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:\nolinkurl{#1}}}

\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\PP}{\mathbb P}
\newcommand{\OO}{\mathcal O}
\newcommand{\E}{\Omega^1_X(\log D)}
\newcommand{\V}{T_X(-\log D)}
\newcommand{\ddc}{dd^c}
\newcommand{\db}{\bar\partial}
\newcommand{\dv}{dV}
\newcommand{\ve}{\varepsilon}
\newcommand{\om}{\omega}
\DeclareMathOperator{\Ric}{Ric}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\vol}{vol}
\DeclareMathOperator{\Sym}{Sym}
\DeclareMathOperator{\Rea}{Re}

\makeatletter
\@ifundefined{subjclassname@2020}
  {\@namedef{subjclassname@2020}{\textup{2020} Mathematics Subject Classification}}{}
\makeatother

\hypersetup{pdftitle={Bigness of logarithmic cotangent bundles for K\"ahler manifolds of finite volume},
  pdfauthor={Xueyuan Wan}}
\title[Bigness of logarithmic cotangent bundles]
{Bigness of logarithmic cotangent bundles\\ for K\"ahler manifolds of finite volume}
\author{Xueyuan Wan}
\address{Xueyuan Wan: Mathematical Sciences Research Center, Chongqing University of Technology, Chongqing 400054, China}
\email{xwan@cqut.edu.cn}

\date{December 13, 2026}
\subjclass[2020]{Primary 32Q05, 32J25; Secondary 14C20, 32Q15}
\keywords{Logarithmic cotangent bundle, holomorphic bisectional curvature, complete K\"ahler metric, finite volume, symmetric differential}

\begin{document}
\begin{abstract}
Let $X$ be a smooth complex projective variety of positive dimension
and $D$ a reduced divisor with simple normal crossings on $X$.
In this paper, we prove that if $X\setminus D$ admits a complete
K\"ahler metric of finite volume with bounded sectional curvature
and negative holomorphic bisectional curvature, then the logarithmic
cotangent bundle of $(X,D)$ is big. The holomorphic sectional
curvature may tend to zero along $D$. By using a mixed integral
estimate, we show that the lengths of logarithmic vector fields
are locally bounded up to the divisor. For each component, the
length of the corresponding logarithmic normal vector tends to
zero even at the crossings.
\end{abstract}
\maketitle

\section{Introduction}

Let $X$ be a smooth complex projective variety of dimension $n\geq 1$
and $D$ a reduced divisor with simple normal crossings on $X$. Set
$M=X\setminus D$. For any point of $D$, take a local holomorphic
coordinate system $z=(z_1,\ldots,z_n)$ such that $D$ is given by
$z_1\cdots z_k=0$. Then the logarithmic cotangent bundle $E=\E$
has a local holomorphic frame
\[
       \frac{dz_1}{z_1},\ldots,\frac{dz_k}{z_k},\,
       dz_{k+1},\ldots,dz_n .
\]
Sections of the dual bundle $V=\V$ are holomorphic vector fields
tangent to each component of $D$. The dual frame is given by
\begin{equation}\label{eq:frame}
   v_j=z_j\frac{\partial}{\partial z_j}\quad(1\leq j\leq k),
   \qquad
   v_j=\frac{\partial}{\partial z_j}\quad(k<j\leq n).
\end{equation}
For $1\leq j\leq k$, note that $v_j$ is nonzero in the fiber of
$V$ even at a point where $z_j=0$. Its image in $T_X$ vanishes
at such a point.

For any positive integer $m$, consider the symmetric differentials
of degree $m$ on $M$ with logarithmic poles along $D$. We are
interested in the dimension of this space as $m\to\infty$.
Let $\pi:Y=\PP(V)\to X$ be the projective bundle of lines in $V$.
For any line $\ell\subset V_x$, restriction gives a surjective map
$E_x\to\ell^*$. In this way we get the hyperplane line
bundle $\OO_Y(1)$, dual to the subbundle $\OO_Y(-1)\subset\pi^*V$.
On the fiber $\pi^{-1}(x)$, the sections of $\OO_Y(m)$ are
homogeneous polynomials of degree $m$ on $V_x$. So one has
\[
   H^0(Y,\OO_Y(m))=H^0(X,\Sym^m E).
\]
Here $H^0$ denotes the space of holomorphic sections and $\Sym^m E$
the $m$-th symmetric power of $E$. We say that $E$ is \emph{big}
if $\OO_Y(1)$ is big. As $\dim Y=2n-1$, this is equivalent to
\begin{equation}\label{eq:growth}
   \limsup_{m\to\infty}
   \frac{h^0(X,\Sym^m E)}{m^{2n-1}}>0 ,
\end{equation}
where $h^0$ denotes the dimension of $H^0$.

\subsection{The question and the main result}
In 1982, Yau asked whether a complete K\"ahler manifold of finite
volume with bounded curvature is biholomorphic to a Zariski open
subset of a projective manifold. He also asked whether its group
of holomorphic automorphisms is finite if, moreover, the holomorphic
bisectional curvature is negative \cite[Problem~36]{Yau82}.

For the case of real sectional curvatures pinched between two
negative constants, Siu and Yau proved the compactification theorem
\cite[Main Theorem]{SY82}. Nadel and Tsuji studied the compactification
problem under assumptions on the Ricci curvature \cite{NT88}.
By the results of Mok and Zhong \cite{MZ89} and Yeung \cite{Yeu91},
a complete K\"ahler manifold of finite volume with bounded sectional
curvature and negative Ricci curvature is quasi-projective
(see also \cite[p.~636]{Lu01}).

Suppose now that $M$ admits a complete K\"ahler metric of finite
volume with bounded sectional curvature and negative holomorphic
bisectional curvature. It is natural to ask whether \eqref{eq:growth}
holds for a given smooth projective compactification of $M$ with
simple normal crossing boundary. This question was raised in the
commentary on Problem~36 \cite[p.~224, question~2]{Research}. In this paper, we give an
affirmative answer to this question. 

Let $\om$ be a K\"ahler metric on $M$. For any nonzero vectors
$a,b\in T^{1,0}_xM$, denote by $B_\om(a,b)$ the holomorphic
bisectional curvature of $\om$ in the directions $a$ and $b$.
In particular, the holomorphic sectional curvature in the direction
$a$ is $H_\om(a)=B_\om(a,a)$ (see Section~\ref{sec:weights} for
the sign convention). In the following theorem the condition
$B_\om<0$ is understood pointwise.

\begin{theorem}\label{thm:main}
Let $\om$ be a complete K\"ahler metric on $M$ with finite volume and
bounded real sectional curvature. Assume that
\[
     B_\om(a,b)<0\qquad
     (x\in M,\quad 0\ne a,b\in T^{1,0}_xM).
\]
Then $\E$ is big. In the coordinates of \eqref{eq:frame}, each function
$|v_j|_\om$ is locally bounded up to $D$. Moreover,
\begin{equation}\label{eq:vanish}
       \lim_{z_j\to 0}\left|z_j\frac{\partial}{\partial z_j}\right|_\om=0
       \qquad (1\leq j\leq k)
\end{equation}
locally uniformly in the remaining variables, including at the crossings.
\end{theorem}

\begin{remark}\label{rem:weaker}
Let $\om$ be a complete K\"ahler metric of finite volume on $M$.
Suppose that for some constant $C>0$,
\[
       \Ric(\om)\geq -C\om,\qquad B_\om\leq 0 \quad\text{on }M,
\]
where $\Ric(\om)$ denotes the Ricci form of $\om$. Suppose further
that there is a point $x_0\in M$ such that
\[
       H_\om(v)<0 \qquad \text{for every }0\ne v\in T^{1,0}_{x_0}M.
\]
Then $\E$ is big. The local boundedness of $|v_j|_\om$ and the
limit \eqref{eq:vanish} in Theorem~\ref{thm:main} also hold.
We give the proof at the end of Section~\ref{sec:proof}.
\end{remark}

\subsection{Earlier results}
If $D$ is empty and the holomorphic bisectional curvature is
negative, then by the curvature formula of Griffiths
\cite[(2.36)--(2.37)]{Gri69} the line bundle $\OO_{\PP(T_X)}(1)$
admits a Hermitian metric of positive curvature. Hence the cotangent
bundle is ample. Brunebarbe, Klingler and Totaro
\cite[Theorem~1.1 and Remark~1.2]{BKT13} showed that the cotangent
bundle is nef and big if $B_\om\leq0$ and $H_\om$ is negative in
every direction at some point. Here nef means that the degree of
the tautological quotient line bundle on any curve is nonnegative.

For a noncompact quotient of a bounded symmetric domain by a
torsion-free lattice, the logarithmic cotangent bundle of a smooth
toroidal compactification is big. This follows from the result of
Brunebarbe on variations of Hodge structure
\cite[Corollary~1.7]{Bru18}. By using a metric on the tautological
line bundle, Cadorel gave another proof and obtained a more general
result \cite[Theorems~1 and~2]{Cad21}. Namely, if $M$ admits a
K\"ahler metric $\om$ such that
\begin{equation}\label{eq:pinching}
               B_\om\leq 0,\qquad H_\om\leq -\kappa<0
\end{equation}
for some positive constant $\kappa$, then $\E$ is big. There is
no assumption on the completeness or the volume of the metric.

Brunebarbe and Cadorel \cite[Definition~2.2 and Theorem~1.6]{BC20}
considered a singular Hermitian metric of seminegative curvature
on the tangent bundle of $M$. Such a metric is finite and positive
definite almost everywhere, and the logarithm of the length of any
local holomorphic section is plurisubharmonic. For the bigness of
the logarithmic cotangent bundle, they assume in addition that the
metric is smooth and satisfies $H_\om\leq-\kappa<0$ on a dense
Zariski open set and that it is smooth and K\"ahler in a neighborhood
of some point.

Let us first consider the determinant of $E$, i.e., the logarithmic
canonical bundle $L=K_X+D$, where $K_X=\bigwedge^n\Omega_X^1$.
Here we use the additive notation $K_X+D=K_X\otimes\OO_X(D)$.
By definition, $L$ is big if and only if $M$ is of log general type.
Nadel and Tsuji proved that $L$ is big if $M$ admits a complete
K\"ahler metric $\om$ with $\Ric(\om)\leq-\om$
\cite[Theorem~2.1]{NT88}. Guenancia obtained the same conclusion
under the second inequality in \eqref{eq:pinching} alone
\cite[Theorem~B]{Gue22}. Under our assumptions one has
\[
                  0<-\Ric(\om)\leq C\om.
\]
Using the finiteness of the volume of $M$, we give a direct proof
of the bigness of $L$ by extending its metric across the divisor.

In general, the ampleness of the determinant of $E$ does not
imply the bigness of the bundle. In fact, take the boundary to be
empty and let $S\subset\PP^3$ be a smooth surface of degree $d\geq5$.
By the adjunction formula, $\det\Omega_S^1=K_S=\OO_S(d-4)$ is ample.
On the other hand, by a theorem of Br\"uckmann \cite{Bru71}, one has
$H^0(S,\Sym^m\Omega_S^1)=0$ for any $m>0$ (see also Schneider
\cite{Sch92} and \cite[Remark~0.2(3)]{BKT13}).
To prove the bigness of $E$, we shall estimate the lengths of the
logarithmic vector fields in \eqref{eq:frame}.

\subsection{The estimate near the divisor}
Assume first that \eqref{eq:pinching} holds. By fixing all the
coordinates except the first one and applying the Schwarz lemma of
Ahlfors \cite{Ahl38} to the punctured disk, we get on a smaller polydisk
\[
     \left|z_1\frac{\partial}{\partial z_1}\right|_\om
                  \leq \frac{C_1}{-\log|z_1|^2}.
\]
See \cite[Proposition~3.1.2 and Corollary~2]{Cad21} and
\cite[Proposition~2.4 and Lemma~2.5]{BC20}.
If the holomorphic sectional curvature tends to zero along $D$, one
cannot in general find such a constant $C_1$. We give an example on
a punctured curve in Section~\ref{sec:example}.

In our case we use the finiteness of the volume as follows. We first
construct a finite measure $\Omega$ on $M$ by taking a nonzero section
of $m(K_X+D)-A$, where $m$ is a suitable positive integer and
$A$ is a very ample line bundle. Away from the zero set
of the section, denote by $P$ the complex Hessian of the logarithm
of the density of $\Omega$. As we shall see, $P$ extends to a
K\"ahler form on the complement of the divisor and is of
Poincar\'e type along $D$. Set $R=-\Ric(\om)$. By comparing
$\Omega$ with $\om^n$ and integrating by parts on the complete
K\"ahler manifold $(M,\om)$, we obtain
\begin{equation}\label{eq:intro-mass}
   \int_M P^{n-1}\wedge\om
   \leq \int_M R^{n-1}\wedge\om
   \leq C^{n-1}\int_M\om^n .
\end{equation}
From the identity
\[
           nP^{n-1}\wedge\om=(\tr_P\om)P^n
\]
we see that $\tr_P\om$ is integrable with respect to $P^n$.

To estimate the lengths we need no pointwise upper bound for the
given metric in terms of $P$. In fact, with respect to $\om$ the
squared lengths of the vector fields in \eqref{eq:frame} are bounded
by a constant times the above trace, since their $P$-lengths are
bounded. So their squared $\om$-lengths are integrable with respect
to $P^n$. The logarithms of these squared lengths are plurisubharmonic.
We add to each of them a small positive multiple of the logarithm
of the squared modulus of a local defining function of the divisor.
By applying the maximum principle and letting this multiple tend to
zero, we obtain the required local bounds. For the normal directions the trace estimate gives an
additional factor $(-\log|z_j|^2)^2$ in the integral estimate, from
which we get \eqref{eq:vanish}. We then follow
\cite[\S3.1]{Cad21} and \cite[\S2.3]{BC20} to prove the bigness
of $\OO_Y(1)$.

\section{Extension of the metric on the logarithmic canonical bundle}
\label{sec:weights}

\subsection{Curvature and volume}
We write $d=\partial+\db$ and $d^c=\frac{i}{2}(\db-\partial)$, so that
$\ddc=i\partial\db$. For a real $(1,1)$-form
$\alpha=i\sum\alpha_{j\bar l}\,dz_j\wedge d\bar z_l$, denote by
$\alpha[a]=\sum\alpha_{j\bar l}a^j\overline{a^l}$ the corresponding
Hermitian form. Inequalities between $(1,1)$-forms are understood
in this sense. In particular, for $\om=i\sum g_{j\bar l}\,dz_j\wedge d\bar z_l$,
one has $|a|_\om^2=\om[a]$. We take the Hermitian inner product
$\langle\, ,\,\rangle$ to be linear in the first variable. The
associated Riemannian metric is
$2\Rea\sum g_{j\bar l}\,dz_j\otimes d\bar z_l$ and its volume form is
$\om^n/n!$.

Let $e_1,\ldots,e_n$ be a local holomorphic frame normal at $x$,
i.e., the frame is orthonormal at $x$ and the first derivatives of the
metric matrix vanish there. Denote by $\Theta$ the curvature of the
Chern connection on $T^{1,0}M$. We choose the sign of $\Theta$ so
that in such a frame
\[
 \langle\Theta(a,\bar a)e_j,e_l\rangle_x
     =-\sum_{\mu,\nu}a^\mu\overline{a^\nu}
        \frac{\partial^2\langle e_j,e_l\rangle}
             {\partial z_\mu\,\partial\bar z_\nu}(x).
\]
With this convention the bisectional curvature and the Ricci form satisfy
\[
   B_\om(a,b)=
   \frac{\langle\Theta(a,\bar a)b,b\rangle}{|a|_\om^2|b|_\om^2},
   \qquad
   R=-\Ric(\om)=\ddc\log\det(g_{j\bar l}).
\]
Taking the trace in a unitary basis $e_1,\ldots,e_n$ at $x$, we get
for any nonzero tangent vector
\begin{equation}\label{eq:ric}
    R[a]=-|a|_\om^2\sum_{l=1}^n B_\om(a,e_l),
    \qquad 0<R\leq C\om .
\end{equation}
The negativity of the bisectional curvature gives $R>0$. For any real unit vector $v$, the
Ricci curvature in the direction of $v$ is the sum of the sectional
curvatures of the planes spanned by this vector and each of the
other vectors of an orthonormal basis containing it. The lower bound
for the sectional curvature therefore gives
$\Ric(\om)\geq -C\om$, i.e., $R\leq C\om$, for some constant $C>0$.

Recall that an upper semicontinuous function is plurisubharmonic
if its restriction to any holomorphic disk is subharmonic or
identically $-\infty$. For a smooth function $\varphi$, this is
equivalent to $\ddc\varphi\geq0$.

With respect to a local holomorphic frame $e$ of a line bundle $F$,
write a singular Hermitian metric as $|e|^2=e^{-\varphi}$, where
$\varphi$ is locally integrable. For another frame $e'=fe$, the
weight is $\varphi-\log|f|^2$. So the currents $\ddc\varphi/(2\pi)$
agree on the overlaps and, if the weights are plurisubharmonic, give
a closed positive current in the first Chern class $c_1(F)$.

Let $F$ be a line bundle on a smooth projective variety $Z$ of
dimension $d$. The volume of $F$ is defined by
\[
        \vol(F)=\limsup_{m\to\infty}
            \frac{d!}{m^d}\,h^0(Z,F^{\otimes m}).
\]
We say that $F$ is big if $\vol(F)>0$. We shall use the following
theorem of Boucksom first for $L=K_X+D$ and then for $\OO_Y(1)$.

\begin{theorem}[{\cite[Theorem~1.2]{Bou02}}]\label{thm:bou}
Let $F$ be a pseudoeffective line bundle on a compact K\"ahler manifold
$Z$ of dimension $d$. Then
\[
       \vol(F)=\max_{T\in c_1(F),\,T\geq0}\int_Z(T_{\rm ac})^d ,
\]
where $T$ ranges over all closed positive $(1,1)$-currents in $c_1(F)$.
Here $T_{\rm ac}$ denotes the absolutely continuous part of $T$ with respect
to a smooth positive volume form on $Z$.
\end{theorem}

Here pseudoeffectivity means the existence of such a current $T$.
On any open set where $T$ is smooth, $T_{\rm ac}$ coincides with
$T$. In particular, to prove that $F$ is big, it suffices to find
a singular Hermitian metric with plurisubharmonic weights $\varphi$
such that $\ddc\varphi$ is smooth and positive definite on some
nonempty open set.

\subsection{An extension lemma}
Berman and Guenancia give the following lemma for a smooth
hypersurface, with a proof due to Bo Berndtsson. We give the
argument for a union of coordinate hyperplanes. Here $\dv$ denotes
Euclidean volume on $\C^n$.

\begin{lemma}[Normal crossings form of {\cite[Lemma~2.7]{BG14}}]\label{lem:extension}
Let $U$ be a polydisk about $0$ in $\C^n$. For $1\leq k\leq n$, set
$S=\{z_1\cdots z_k=0\}$ and $U^*=U\setminus S$.
Suppose that $\varphi$ is plurisubharmonic on $U^*$ and that
\[
             \int_{U^*} e^\varphi
                    \frac{\dv}{|z_1\cdots z_k|^2}<\infty .
\]
Then $\varphi(z)$ tends to $-\infty$ as $z$ approaches any point of $S$
from $U^*$. The extension defined by setting $\varphi=-\infty$ on $S$
is plurisubharmonic on $U$.
\end{lemma}

\begin{proof}
Let $U'\Subset U$ be a smaller concentric polydisk. For any
$z\in U'\setminus S$, denote by $Q_z$ the polydisk with center $z$
and radius $c|z_j|$ in the $j$th variable for $j\leq k$ and radius
$r$ in the other variables. Take $0<c\leq1/2$ and $r>0$ sufficiently
small so that $Q_z\subset U^*$ for all such $z$. Applying the submean
inequality in each variable to the plurisubharmonic function
$e^\varphi$ and using $|w_j|\leq(1+c)|z_j|$ for $w\in Q_z$ and
$j\leq k$, we get
\begin{align}
       e^{\varphi(z)}
       &\leq \frac{1}{\pi^n c^{2k} r^{2(n-k)} |z_1\cdots z_k|^2}
             \int_{Q_z} e^{\varphi(w)}\,\dv(w) \notag\\
       &\leq C_2\int_{Q_z} e^{\varphi(w)}
                       \frac{\dv(w)}{|w_1\cdots w_k|^2}.
                       \label{eq:shrinking}
\end{align}
The volume of $Q_z$ tends to zero as soon as one of the first
$k$ coordinates tends to zero. By absolute continuity of the
integral, the last term also tends to zero, uniformly in the remaining
coordinates for $z\in U'\setminus S$. Hence $e^{\varphi(z)}\to 0$, i.e.,
$\varphi(z)\to-\infty$ as $z$ approaches $S$ in $U'$. Since the
union of the coordinate hyperplanes is pluripolar, the extension
of $\varphi$ by $-\infty$ on $S$ is plurisubharmonic
(see \cite[Ch.~I, Theorem~5.24]{Dem12}).
\end{proof}

\subsection{The determinant metric}
Suppose that $\om$ has finite volume and negative Ricci curvature.
For a complete metric, one can prove that $M$ is of log general
type by constructing square-integrable pluricanonical forms with
prescribed jets and extending them to the compactification
(see \cite[Proposition~36.6]{Research}). Here we extend the
metric on the logarithmic canonical bundle itself.

Let $U$ be a coordinate polydisk as in \eqref{eq:frame} and set
$U^*=U\setminus D$. Over $U$ the logarithmic canonical bundle
$L=\det E$ has a local frame given by
\[
        \tau=\frac{dz_1\wedge\cdots\wedge dz_n}{z_1\cdots z_k}.
\]
With respect to this frame, the metric induced by $\om$ on
$L|_M=K_M$ has weight $\varphi$ given by
\begin{equation}\label{eq:det}
      |\tau|_\om^2=e^{-\varphi},\qquad
      e^\varphi=|z_1\cdots z_k|^2\det(g_{j\bar l}).
\end{equation}
In his study of complete K\"ahler surfaces, Yeung
\cite[Proposition~(2.2), p.~149]{Yeu90} proved that this weight is
locally bounded above near the boundary. He observed that the same
argument applies in higher dimensions.

Since $\log|z_j|^2$ is pluriharmonic on $U^*$ for $1\leq j\leq k$,
one has $\ddc\varphi=R$ there. Thus the weight is plurisubharmonic.
Moreover, by the finite volume assumption,
\[
        \int_{U^*}e^\varphi\frac{\dv}{|z_1\cdots z_k|^2}
        =\frac{1}{2^n n!}\int_{U^*}\om^n<\infty .
\]
By Lemma~\ref{lem:extension}, $\varphi$ extends to a plurisubharmonic
function on $U$ whose value at any $p\in U\cap D$ is
$\limsup_{U^*\ni z\to p}\varphi(z)$. As a change of frame adds a
pluriharmonic function to the weight, the extended weights define a
singular Hermitian metric on the logarithmic canonical bundle.
On $M$ its normalized curvature current is just $R/(2\pi)$. By
Theorem~\ref{thm:bou},
\begin{equation}\label{eq:logbig}
            \vol(K_X+D)\ \geq\ \frac{1}{(2\pi)^n}\int_M R^n>0 .
\end{equation}
In this argument we have used neither completeness nor a uniform
lower bound for the Ricci curvature.

\section{A mixed integral on a complete K\"ahler manifold}
\label{sec:mixed}

Let $u$ be a smooth real-valued function on a complete K\"ahler
manifold $(M,\om)$ of finite volume. Assume that $\ddc u\geq-C_0\om$
and that $e^{au}$ is integrable for some $a>0$. Consider first
the integral of $\ddc u\wedge\om^{n-1}$. For the Laplacian
$\Delta=\operatorname{div}\operatorname{grad}$,
one has
\[
    \ddc u\wedge\om^{n-1}=\frac{\Delta u}{2n}\om^n .
\]
From the lower bound for $\ddc u$ we get $\Delta u\geq-2nC_0$.
Since $M$ has finite volume, the negative part of $\Delta u$ is
integrable. For a compact manifold the integral of the Laplacian
vanishes by Stokes' theorem. In the noncompact case, if
$\int_M\Delta u\,\om^n$ were positive, possibly $+\infty$, then
by Yau's theorem \cite[Theorem~1]{Yau76} applied to $e^u$,
the function $e^{au}$ could not be integrable. Thus
$\int_M\Delta u\,\om^n\leq0$.

We need a similar inequality with $\om^{n-1}$ replaced by a product
of closed semipositive forms. The integral of this product against
$\om$ is not known a priori to be finite. In the following variant we replace one
factor of $\beta=B+\ddc u$ by $B$ at each step of the induction.

\begin{lemma}\label{lem:mixed}
Let $(M,\om)$ be a complete K\"ahler manifold of dimension $n$ with
$\int_M\om^n<\infty$. Let $B$ be a smooth closed real $(1,1)$-form
on $M$ and $u$ a smooth real function on $M$. Assume that
\[
        0\leq B\leq C_0\om,\qquad
        \beta=B+\ddc u\geq0,\qquad
        \int_M e^{au}\om^n<\infty
\]
for some constants $C_0,a>0$. Let $p$ and $q$ be nonnegative integers
with $p+q\leq n$. Then for every $0\leq\delta\leq a$, we have
\begin{equation}\label{eq:weighted}
  \int_M e^{\delta u}\beta^p\wedge B^q\wedge\om^{n-p-q}
  \leq \int_M e^{\delta u}B^{p+q}\wedge\om^{n-p-q}.
\end{equation}
Taking $q=\delta=0$ and using $B\leq C_0\om$, we obtain
\begin{equation}\label{eq:mixed}
    \int_M\beta^p\wedge\om^{n-p}
    \leq \int_M B^p\wedge\om^{n-p}
    \leq C_0^p\int_M\om^n.
\end{equation}
\end{lemma}

\begin{proof}
Fix $0<\delta\leq a$ and denote by $I_{p,q}$ the integral on the
left-hand side of \eqref{eq:weighted}. For $p=0$, we have equality
in \eqref{eq:weighted}. Moreover, the inequality
\[
       I_{0,q}\leq C_0^q\int_M(1+e^{au})\om^n
\]
shows that $I_{0,q}$ is finite. We shall prove by induction on $p$
that for all admissible $q$,
\begin{equation}\label{eq:iteration}
                     I_{p,q}\leq I_{p-1,q+1}\quad(p\geq 1).
\end{equation}
Assume that the estimates hold up to $p-1$. For any admissible $q$, set
\[
            T=\beta^{p-1}\wedge B^q\wedge\om^{n-p-q}.
\]
Then $T$ is a closed $(n-1,n-1)$-form. By the semipositivity of
the factors of $T$, one has $i\xi\wedge\bar\xi\wedge T\geq0$ for
any $(1,0)$-form $\xi$. By the induction hypothesis,
\[
   \int_M e^{\delta u}\om\wedge T=I_{p-1,q}<\infty,
   \qquad
   \int_M e^{\delta u}B\wedge T=I_{p-1,q+1}<\infty.
\]

We work on each connected component separately. Fix a point $o\in M$. For $j=1,2,\ldots$,
let $\chi_j$ be equal to $1$ on the ball of radius $j$ centered
at $o$ and to $0$ outside the concentric ball of radius $2j$.
Between the two spheres choose $\chi_j$ to decrease linearly with
the distance from $o$. By completeness, $\chi_j$ has compact support. Moreover,
$\chi_j$ is Lipschitz, $0\leq\chi_j\leq1$ and, for some absolute
constant $c$, $i\partial\chi_j\wedge\db\chi_j\leq c j^{-2}\om$
almost everywhere.

To justify integration by parts, fix a relatively compact
neighborhood of the support of $\chi_j$. By a partition of unity
and convolution in local coordinates, we can approximate $\chi_j$
uniformly by smooth functions compactly supported in this neighborhood,
with first derivatives converging in $L^2$ to those of $\chi_j$.
All the other factors are smooth on the compact closure, so we may
pass to the limit.

Set $\chi=\chi_j$. Since the integral of
$i\partial(\chi^2 e^{\delta u}\db u\wedge T)$ over $M$ vanishes, we get
\begin{align*}
  \int_M\chi^2 e^{\delta u}\ddc u\wedge T
   &=-\Rea\int_M i e^{\delta u}
         \big(\delta\chi^2\partial u+2\chi\partial\chi\big)
         \wedge\db u\wedge T\\
   &\leq\frac{1}{\delta}\int_M e^{\delta u}
               i\partial\chi\wedge\db\chi\wedge T .
\end{align*}
Here the inequality follows by taking
$\xi=\sqrt{\delta}\,\chi\partial u+\delta^{-1/2}\partial\chi$
in $i\xi\wedge\bar\xi\wedge T\geq0$ and expanding. Adding the term
involving $B$ and using the estimate for the derivative of the cutoff
function, we obtain
\[
  \int_M\chi_j^2 e^{\delta u}\beta\wedge T
     \leq I_{p-1,q+1}+\frac{c}{\delta j^2}I_{p-1,q}.
\]
As $j\to\infty$, the cutoffs tend pointwise to one and the error
term tends to zero. By Fatou's lemma applied to the left-hand side,
we get \eqref{eq:iteration}. Hence by induction,
$I_{p,q}\leq I_{0,p+q}$.

Now let $\delta$ decrease to zero. The integrand on the right-hand
side of \eqref{eq:weighted} is bounded by the integrable form
$C_0^{p+q}(1+e^{au})\om^n$. By dominated convergence on the right
and Fatou's lemma on the left, we obtain \eqref{eq:weighted} for
$\delta=0$. Taking $q=0$ gives \eqref{eq:mixed}.
\end{proof}

\section{Comparison with a density that has logarithmic poles}
\label{sec:cusp}

\subsection{A section of the logarithmic canonical bundle}
Let $A$ be a very ample line bundle on $X$. We endow it with a
smooth Hermitian metric of positive curvature, for instance the
pullback of the Fubini--Study metric by the embedding associated
to $A$. For a local holomorphic frame $e_A$ of $A$, write
$|e_A|^2=e^{-\phi_A}$ and set $\theta=\ddc\phi_A$.
From \eqref{eq:logbig} and Kodaira's lemma
\cite[Proposition~2.2.6]{Laz04}, there exist an integer $m>0$
and a section
\begin{equation}\label{eq:section}
                   0\ne\sigma\in H^0(X,mL-A).
\end{equation}

In fact, let $H\in|A|$ be a general hyperplane section. By
\eqref{eq:logbig}, there exists a constant $c_1>0$ such that
$h^0(X,mL)\geq c_1m^n$ for arbitrarily large $m$. To estimate
$h^0(H,mL|_H)$, take a positive integer $b$ such that $bA-L$
is very ample. Let $s$ be a section of $bA-L$ which does not
vanish identically on any component of the smooth divisor $H$.
Multiplication by $s^m$ gives an injection of $H^0(H,mL|_H)$
into $H^0(H,mbA|_H)$. So by the Hilbert polynomial of $H$ one has
\[
h^0(H,mL|_H)\leq h^0(H,mbA|_H)=O(m^{n-1}).
\]
This also holds when $H$ consists of finitely many points.
Hence $h^0(X,mL)>h^0(H,mL|_H)$ for some $m$. Taking a nonzero
element of the kernel of the restriction map
$H^0(X,mL)\to H^0(H,mL|_H)$ and dividing by a defining section
of the hyperplane divisor, we obtain \eqref{eq:section}.

\subsection{A metric of Poincar\'e type}
Let $D=\sum_{\ell=1}^N D_\ell$ be the irreducible decomposition of
the divisor. For each $\ell$, endow $\OO_X(D_\ell)$ with a smooth
Hermitian metric and let $s_\ell$ be a holomorphic section with
divisor $D_\ell$. For a sufficiently large constant $b_0$, set
\begin{equation}\label{eq:poincare}
 \rho_\ell=b_0-\log\|s_\ell\|^2,\qquad
 P=\frac{1}{m}\theta-2\sum_{\ell=1}^N\ddc\log\rho_\ell
 \quad\text{on } M .
\end{equation}
Up to a constant factor, $P$ is a metric of Carlson--Griffiths
type (see \cite{CG72} and \cite[Lemma~1.1 and Definition~1.4]{Gue14}).
Indeed, the additive constant can be absorbed by rescaling the
metrics on the divisor line bundles. Near $D$ we compare $P$ with
the model metric $P_0$ in \eqref{eq:model}.

On $M$ the form $\ddc\rho_\ell$ is just the curvature
form of $\OO_X(D_\ell)$ with the above metric. By compactness of $X$,
we can take $b_0$ so large that $\rho_\ell\geq1$ for all $\ell$ and
\[
 \frac{1}{2m}\theta\ \leq\
 \frac{1}{m}\theta-2\sum_\ell\frac{\ddc\rho_\ell}{\rho_\ell}
 \ \leq\ \frac{3}{2m}\theta .
\]
Since the last term in the formula
\[
     -\ddc\log\rho_\ell
       =-\frac{\ddc\rho_\ell}{\rho_\ell}
           +\frac{i\partial\rho_\ell\wedge\db\rho_\ell}{\rho_\ell^2}
\]
is semipositive, we get $P\geq\frac{1}{2m}\theta$. Hence $P$
is a K\"ahler form.

Take a relatively compact coordinate polydisk as in \eqref{eq:frame}
with $|z_j|<1/2$. After renumbering the components of $D$ and shrinking
the polydisk, we may assume that its closure meets only $D_1,\ldots,D_k$,
in the order of the corresponding coordinate hyperplanes. Set
$t_j=-\log|z_j|^2$ for $1\leq j\leq k$ and let
\begin{equation}\label{eq:model}
    P_0=i\sum_{j=1}^k\frac{dz_j\wedge d\bar z_j}{|z_j|^2 t_j^2}
              +i\sum_{j=k+1}^n dz_j\wedge d\bar z_j .
\end{equation}
We claim that $P\asymp P_0$, i.e., $P\leq C P_0$ and $P_0\leq C'P$,
where $C$ and $C'$ here are positive constants depending on the chart.

In fact, for $1\leq j\leq k$, write $\rho_j=t_j+\psi_j$, where
$\psi_j$ is smooth on the closure of the polydisk. Since $\psi_j$
is bounded and $\rho_j$ and $t_j$ have positive lower bounds,
one has $\rho_j\asymp t_j$. From
$\partial\rho_j=-dz_j/z_j+\partial\psi_j$ and the boundedness of
$\partial\psi_j$, we get for any tangent vector $a$
\[
 \frac{|\partial\rho_j(a)|^2}{\rho_j^2}
       \leq c_2\left(\frac{|a^j|^2}{|z_j|^2 t_j^2}+\theta[a]\right),
 \qquad
 \frac{|a^j|^2}{|z_j|^2 t_j^2}
       \leq c_3\left(\frac{|\partial\rho_j(a)|^2}{\rho_j^2}+\theta[a]\right).
\]
For the components $D_\ell$ with $\ell>k$, the corresponding
terms in $P$ are smooth on the closure of the polydisk. As
$|z_j|^2t_j^2$ is bounded, $\theta$ is bounded from above by a
constant multiple of $P_0$. Summing the first inequalities gives
$P\leq C P_0$. From the second inequalities and $\theta\leq 2mP$,
we obtain $P_0\leq C'P$.

\subsection{Comparing the two densities}
With respect to the frame $\tau$ in \eqref{eq:det} and a local
holomorphic frame $e_A$ of $A$, write
$\sigma=F\tau^{\otimes m}\otimes e_A^{-1}$, where $F$ is holomorphic.
On $M$, consider the nonnegative density
\begin{equation}\label{eq:density}
     \Omega=|F|^{2/m} e^{\phi_A/m}\,
           i^{n^2}\tau\wedge\bar\tau
           \prod_{\ell=1}^N\rho_\ell^{-2}.
\end{equation}
If we change $\tau$ to $f\tau$ and $e_A$ to $g e_A$, then $F$
is replaced by $g f^{-m}F$ and $\phi_A$ by $\phi_A-\log|g|^2$.
Substituting in \eqref{eq:density}, we see that $\Omega$ is
well defined. The last factor in \eqref{eq:density} makes the
poles of $i^{n^2}\tau\wedge\bar\tau$ integrable. In fact, one has
\[
    i^{n^2}\tau\wedge\bar\tau
           =\frac{2^n\,\dv}{|z_1\cdots z_k|^2},\qquad
    \int_0^{1/2}\frac{dr}{r(-\log r^2)^2}<\infty .
\]
The functions $|F|^{2/m}$ and $e^{\phi_A/m}$ are locally bounded
on $X$. By the above comparison of the weights and compactness
of $X$, we obtain $\int_M\Omega<\infty$.

For any smooth positive density $\nu=h\,\dv$, set
$\ddc\log\nu=\ddc\log h$. Under a change of coordinates, $\log h$
changes by the logarithm of the squared modulus of a nowhere
vanishing holomorphic Jacobian. This term is annihilated by $\ddc$,
so that $\ddc\log\nu$ is well defined. Denote by $Z_\sigma$ the
zero set of $\sigma$ in $M$. On $M\setminus Z_\sigma$, one has
\begin{equation}\label{eq:hessians}
    \ddc\log\Omega=P,\qquad \ddc\log\om^n=R.
\end{equation}
Indeed, the logarithm of $|F|^{2/m}$ is pluriharmonic there, and
the exponent $-2$ of $\rho_\ell$ accounts for the coefficient of
the corresponding term in \eqref{eq:poincare}.

To deal with the singularities of $u=\log(\Omega/\om^n)$ along
$Z_\sigma$, we apply Lemma~\ref{lem:mixed} with $B=R$ to a
regularization of $u$. For any $\ve>0$, set
\begin{equation}\label{eq:regularize}
    u_\ve=\frac1m\log\left(\ve+\left(\frac{\Omega}{\om^n}\right)^m\right),
    \qquad \beta_\ve=R+\ddc u_\ve .
\end{equation}
Locally, $(\Omega/\om^n)^m$ is the product of $|F|^2$ and a smooth
positive function on $M$. Hence $u_\ve$ is smooth on the whole of $M$.
The inequality
\[
                 e^{u_\ve}\om^n\leq\ve^{1/m}\om^n+\Omega
\]
and the integrability of both terms on the right show that
$u_\ve$ satisfies the integrability condition with $a=1$.

On $M\setminus Z_\sigma$ one has $\ddc u=P-R$ by \eqref{eq:hessians}.
Set $\lambda_\ve=e^{mu}/(\ve+e^{mu})$. By differentiating
\eqref{eq:regularize}, we get
\begin{align*}
      \partial u_\ve&=\lambda_\ve\partial u,\\
      \beta_\ve
          &=(1-\lambda_\ve)R+\lambda_\ve P
            +m\lambda_\ve(1-\lambda_\ve)i\partial u\wedge\db u .
\end{align*}
Thus $\beta_\ve\geq0$ on $M\setminus Z_\sigma$ and hence on $M$
by continuity. By \eqref{eq:ric} and Lemma~\ref{lem:mixed},
\[
   \int_M\beta_\ve^p\wedge\om^{n-p}
          \leq\int_M R^p\wedge\om^{n-p}
          \leq C^p\int_M\om^n \qquad (0\leq p\leq n).
\]
As $\ve\downarrow0$, $\beta_\ve$ converges to $P$ smoothly on
compact subsets of $M\setminus Z_\sigma$. Since $Z_\sigma$ is a
proper analytic subset of $M$, it has measure zero. Applying
Fatou's lemma to the nonnegative densities on the left, we get
\begin{equation}\label{eq:p-mass}
       \int_M P^p\wedge\om^{n-p}
          \leq\int_M R^p\wedge\om^{n-p}
          \leq C^p\int_M\om^n .
\end{equation}
Taking $p=n-1$ gives \eqref{eq:intro-mass}.

\section{Logarithmic vector fields and the tautological line bundle}
\label{sec:proof}

\subsection{The logarithm of the squared length}
On $M$ and on $\pi^{-1}M$ we shall use Griffiths' curvature formula
for the tautological bundle \cite[(2.36)]{Gri69} in the following
local form. See also \cite[proof of Lemma~1.3]{BKT13} and
\cite[\S3.1, (7)]{Cad21}.

Let $s$ be a nowhere vanishing holomorphic section of a Hermitian
holomorphic vector bundle $(W,h)$. Denote by $\nabla'$ the $(1,0)$
part of the Chern connection and by $\Theta_W$ its curvature.
Set $f=|s|_h^2$. At a given point, choose a normal holomorphic
frame. By differentiating $f$ in this frame, we get
\[
   \partial f(a)=\langle\nabla'_a s,s\rangle_h,\qquad
   (\ddc f)[a]=|\nabla'_a s|_h^2
                -\langle\Theta_W(a,\bar a)s,s\rangle_h .
\]
In fact, the first derivatives of the metric matrix vanish at the
given point and its second derivatives give the curvature term.
Differentiating the coefficients of $s$ and their conjugates gives
$|\nabla'_a s|_h^2$. By taking the orthogonal decomposition of
$\nabla'_a s$ with respect to the line spanned by $s$, we obtain
\begin{align}
  (\ddc\log f)[a]
    &=\frac{(\ddc f)[a]}{f}-\frac{|\partial f(a)|^2}{f^2}\notag\\
    &=-\frac{\langle\Theta_W(a,\bar a)s,s\rangle_h}{|s|_h^2}
        +\frac{|(\nabla'_a s)^\perp|_h^2}{|s|_h^2},
         \label{eq:griff}
\end{align}
where $\perp$ denotes the projection onto the orthogonal complement
of $\C s$. Now take $W=T^{1,0}M$, $s=v_j$ and set $u_j=|v_j|_\om^2$.
By the negativity of the holomorphic bisectional curvature and
\eqref{eq:griff}, $\log u_j$ is plurisubharmonic on $U^*$. So is
$u_j$, as is seen either from the formula for $\ddc f$ or from the
fact that $\exp$ is increasing and convex.

\subsection{Boundedness and vanishing at the boundary}
Let $U$ be a coordinate polydisk as above. On the complement of the
divisor, $P$ is comparable to the metric $P_0$ in \eqref{eq:model}.
Denote by $\tr_P\om$ the sum of the eigenvalues of $\om$ with
respect to $P$. In a $P$-unitary basis diagonalizing $\om$, one has
\begin{equation}\label{eq:trace}
     |v|_\om^2\leq(\tr_P\om)|v|_P^2,\qquad
     (\tr_P\om)P^n=n\om\wedge P^{n-1}.
\end{equation}
By \eqref{eq:p-mass} with $p=n-1$, $\tr_P\om$ is integrable
with respect to $P^n$. Since $|v_j|_{P_0}^2=t_j^{-2}$ for $j\leq k$,
$|v_j|_{P_0}^2=1$ for $j>k$ and $P\asymp P_0$, we get from
\eqref{eq:trace} with $v=v_j$
\begin{equation}\label{eq:integrability}
    \int_{U^*} u_j P_0^n<\infty\quad (1\leq j\leq n),\qquad
    \int_{U^*} t_j^2 u_j P_0^n<\infty\quad(1\leq j\leq k).
\end{equation}
The first estimate gives local boundedness, and the second gives
\eqref{eq:vanish}, as we shall see below.

Fix $j$. For any $\eta>0$, the function
\[
             w_\eta=\log u_j+\eta\sum_{l=1}^k\log|z_l|^2
\]
is plurisubharmonic on $U^*$. From $P_0^n=2^n n!\,\dv/
\prod_{l=1}^k(|z_l|^2 t_l^2)$, we get
\[
    \int_{U^*} e^{w_\eta}\frac{\dv}{|z_1\cdots z_k|^2}
       =\frac{1}{2^n n!}\int_{U^*}
               u_j\prod_{l=1}^k(t_l^2 e^{-\eta t_l})\, P_0^n.
\]
For any fixed $\eta>0$, the function $t^2e^{-\eta t}$ is bounded
for $t\geq0$. So the integral on the right is finite by the first
inequality above. By Lemma~\ref{lem:extension}, $w_\eta$ extends
as a plurisubharmonic function with value $-\infty$ on the
coordinate hyperplanes defining the divisor.

Take $0<r<1$ such that the closed polydisk $|z_l|\leq r$,
$1\leq l\leq n$, is contained in $U$. Denote by $K$ the subset
where $|z_l|=r$ for $1\leq l\leq k$. Applying the maximum principle
to $w_\eta$ successively in $z_1,\ldots,z_k$, we obtain for each
point $z$ of the polydisk
\[
   w_\eta(z)\leq \sup_{w\in K} w_\eta(w)
     \leq \sup_{w\in K}\log u_j(w).
\]
Here the term added to the logarithm in the definition of $w_\eta$
is equal to $\eta k\log r^2\leq0$ on $K$. Since $K$ is a compact
subset of $U^*$, the last supremum is finite and independent of
$\eta$. Letting $\eta\downarrow0$ at any point of the polydisk
outside $D$, we see that $\log u_j$ is bounded from above by the
same constant. Hence $u_j$ is locally bounded and extends across
$D$ as a plurisubharmonic function
\cite[Ch.~I, Theorem~5.24]{Dem12}.

Assume now that $j\leq k$. Since each $|z_l|^2 t_l^2$ is bounded
from above, we get from the second estimate in \eqref{eq:integrability}
\begin{equation}\label{eq:one}
                 \int_{U^*}u_j(w)\frac{\dv(w)}{|w_j|^2}<\infty .
\end{equation}
Let $z$ belong to the concentric polydisk of half the radius and
assume that $z_j\ne0$. As in \eqref{eq:shrinking}, we apply the
submean inequality to the plurisubharmonic extension of $u_j$ on
a polydisk centered at $z$ of radius $|z_j|/2$ in the $z_j$-variable.
In \emph{all} the other variables we may now take a fixed small
radius, since the function extends across the other components of
the divisor. On this polydisk $|w_j|\leq 3|z_j|/2$. As the coordinate
hyperplanes have Lebesgue measure zero, we get
\[
         u_j(z)\leq C_3\int_{U^*\cap\{|w_j|<2|z_j|\}}
                          u_j(w)\frac{\dv(w)}{|w_j|^2}.
\]
By \eqref{eq:one}, the last integral tends to zero as $|z_j|\to0$.
The bound is independent of the remaining coordinates. This proves
\eqref{eq:vanish} also at the intersections of the components of $D$.

\subsection{The induced metric on the tautological quotient}
\begin{proof}[Completion of the proof of Theorem~\ref{thm:main}]
Following \cite[Lemma~3.1.1 and proof of Theorem~6]{Cad21}, we use
\eqref{eq:griff} to compute the curvature of the induced metric on
$\OO_Y(1)$ over $M$. The local bounds for $|v_j|_\om$ will allow
us to extend the weights of this metric across $\pi^{-1}D$.

Let $g$ be the Hermitian metric on $V|_M=T^{1,0}M$ associated with $\om$.
On $\pi^{-1}M$, the restriction of the pullback metric $\pi^*g$ on
$\pi^*V$ to $\OO_Y(-1)$ induces by duality a metric on $\OO_Y(1)$. Let $s$
be a local holomorphic frame of $\OO_Y(-1)$. The weight of this
metric with respect to the dual frame is $\Phi=\log|s|_{\pi^*g}^2$.
For any $y=(x,[v])\in\pi^{-1}M$ and $a\in T_y^{1,0}Y$, set
$b=d\pi_y(a)$. By applying \eqref{eq:griff} to the pullback bundle,
we see that the first term of $(\ddc\Phi)[a]$ is
\[
          -\frac{\langle\Theta(b,\bar b)s(y),s(y)\rangle_g}
                        {|s(y)|_g^2}.
\]
For $b\ne0$, one has $(\ddc\Phi)[a]>0$ by the negativity of the
holomorphic bisectional curvature and the nonnegativity of the
second term. For a nonzero vertical vector $a$, we have $b=0$.
Take an orthonormal basis of $V_x$ such that $[v]=[1:0:\cdots:0]$. In terms of the affine coordinates
$[1:\zeta_2:\cdots:\zeta_n]$ on the fiber over $x$, we take
$(1,\zeta_2,\ldots,\zeta_n)$ as a local frame of $\OO_Y(-1)$.
With respect to the dual frame the weight is just
\[
                   \log\left(1+\sum_{l=2}^n|\zeta_l|^2\right).
\]
The complex Hessian of this function at the origin corresponding
to $[v]$ is the identity matrix. Thus $\ddc\Phi$ is positive
definite on $\pi^{-1}M$.

Near a point of $\pi^{-1}D$ we take a local holomorphic frame of
the tautological subbundle defined across the inverse image of the
divisor. Write $s=\sum_{j=1}^n f_j\pi^*v_j$, where the $f_j$ are
holomorphic on the whole neighborhood. Let $U$ be a smaller
neighborhood relatively compact in it. On $U\cap\pi^{-1}M$, we have
\[
          |s|_{\pi^*g}^2
               \leq \left(\sum_j|f_j|^2\right)
                    \left(\sum_j u_j\circ\pi\right).
\]
Since the $f_j$ are bounded on $U$ and the $u_j$ are locally
bounded up to $D$, the weight $\Phi$ is locally bounded from above
near $\pi^{-1}D$. So by taking upper limits we get a plurisubharmonic
extension of $\Phi$ across $\pi^{-1}D$. As in Section~\ref{sec:weights},
the extended weights have the same transformation law under a change
of frame. Hence $\ddc\Phi/(2\pi)$ defines a closed positive current
in $c_1(\OO_Y(1))$ on $Y$, smooth and positive definite on
$\pi^{-1}M$. By applying Theorem~\ref{thm:bou} to the smooth
projective variety $Y$, we obtain \eqref{eq:growth}.

In the case $n=1$, the mixed integral in the application of
\eqref{eq:trace} is just $\int_M\om$ and the fibers of $\pi$ are
points. If $D$ is empty, the metric on $\OO_Y(1)$ is smooth on
the whole of $Y$.
\end{proof}

\begin{proof}[Proof of Remark~\ref{rem:weaker}]
Since $B_\om\leq0$ and $\Ric(\om)\geq-C\om$, the trace formula
in \eqref{eq:ric} gives $0\leq R\leq C\om$ on $M$. At $x_0$, for
each nonzero vector $a$, we may take $e_1=a/|a|_\om$. Then
$R[a]\geq -|a|_\om^2 H_\om(a)>0$. By continuity $R$ is
positive definite in a neighborhood of this point, which suffices
for \eqref{eq:logbig}. Once we have chosen the section defining
the auxiliary density, the integral estimates and the extension
of the weights require only the curvature conditions $R\geq0$,
$B_\om\leq0$ and the lower bound for the Ricci curvature.

By compactness of the unit sphere at $x_0$, one has $H_\om\leq-\kappa$
on this sphere for some $\kappa>0$. By \cite[Lemma~1.4]{BKT13},
there exists a nonzero vector $v$ at $x_0$ such that
$B_\om(v,b)\leq-\kappa/2$ for any $b\ne0$. By K\"ahler symmetry,
$B_\om(b,v)=B_\om(v,b)\leq-\kappa/2$. The same computation as above
shows that $\ddc\Phi$ is positive definite at $(x_0,[v])$ and hence
on a neighborhood of this point. So we can still apply
Theorem~\ref{thm:bou}.
\end{proof}

\section{An end on a punctured curve}\label{sec:example}

We give an example on a punctured curve for which \eqref{eq:vanish}
holds but the inverse logarithmic bound in the introduction
fails. As in \cite[Proposition~36.10]{Research}, we change the
lengths of the circles in a cusp. We make this change in a fixed
holomorphic coordinate.

Endow $M=\PP^1\setminus\{0,1,\infty\}$ with the complete hyperbolic
metric of curvature minus one. By \cite[\S1, (1)]{Wol07}, in a
suitable holomorphic coordinate $z$ centered at a puncture we have
\[
             ds_0^2=\frac{|dz|^2}{|z|^2t^2}
                     =\frac{dt^2+d\vartheta^2}{t^2},
       \qquad t=-\log |z|,\quad \vartheta=\arg z.
\]

Let $0<\gamma<1$ and let $\chi$ be a smooth convex function on
$\R$ such that $\chi(s)=0$ for $s\leq0$ and $\chi'(s)=1$ for
$s\geq1$. For instance, take for $\chi''$ any nonnegative smooth
function of integral one with compact support in $(0,1)$.
Integrating twice from $-\infty$, we obtain such a function $\chi$
with $0\leq\chi'\leq1$. For a sufficiently large constant $T$,
set
\[
       ds^2=e^{2h(t)}(dt^2+d\vartheta^2),\qquad
       h(t)=-\log t+\frac{\gamma}{2}\chi(\log(t/T)).
\]
Since $\chi(\log(t/T))=0$ for $t\leq T$, the above metric coincides
with $ds_0^2$ there. So it extends smoothly to the whole surface
by taking the original metric outside this cusp.

On a Riemann surface any Hermitian metric is K\"ahler. Denote
the K\"ahler form of $ds^2$ by $\om$. With our convention the
Gaussian curvature $K$ coincides with the holomorphic bisectional
curvature. For $ds^2$ on the cusp, one has
\[
       K=-e^{-2h}h'',\qquad
       h''(t)=\frac{1}{t^2}
          \left(1-\frac{\gamma}{2}\chi'(\log(t/T))
                   +\frac{\gamma}{2}\chi''(\log(t/T))\right).
\]
From $0\leq\chi'\leq1$ and $\chi''\geq0$, we get $h''>0$ and hence
$K<0$. Moreover, for $t\geq eT$ one has $\chi'(\log(t/T))=1$.
So there exists a constant $c>0$ such that
\[
       e^{2h}=c\,t^{-2+\gamma},\qquad
       K=-c^{-1}(1-\gamma/2)t^{-\gamma}
       \qquad (t\geq eT).
\]
Thus the curvature is bounded on $M$ and tends to zero at this
puncture.

Note that for $0<\gamma<1$, one has
\[
       \int_{eT}^{\infty}t^{-2+\gamma}\,dt<\infty,\qquad
       \int_{eT}^{\infty}t^{-1+\gamma/2}\,dt=\infty.
\]
The first integral gives the finiteness of the area of the cusp.
On the other hand, the length of any curve tending to the puncture
is bounded from below by $\int e^h|dt|$, which is infinite by the
second integral. Hence the new metric is complete and has finite
area, since we have made no change near the other two punctures.

With respect to $ds_0^2$, the length of the logarithmic vector
field $z\partial/\partial z$ is comparable to $t^{-1}$. For the
new metric, we get
\[
      \left|z\frac{\partial}{\partial z}\right|_\om
                      \asymp t^{-1+\gamma/2}.
\]
In particular, this length tends to zero, whereas its product
with $t$ tends to infinity. So under the assumptions of
Theorem~\ref{thm:main} the given metric need not be bounded from
above by a constant multiple of the Poincar\'e metric near the
puncture.

\medskip

\noindent\textbf{Acknowledgments.}
Xueyuan Wan was supported by the National Key R\&D Program of China (Grant No.~2024YFA1013200) and the National Natural Science Foundation of China (Grant No.~12671100). The author used ChatGPT as auxiliary tools in this work.
The author completed and verified all mathematical arguments and
takes full responsibility for the content of this paper.

\end{document}